\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,xcolor,hyperref}
\definecolor{ink}{HTML}{184953}
\hypersetup{colorlinks=true,allcolors=ink,pdftitle={Stable prime ideals in free commutative Rota-Baxter algebras},pdfauthor={PeiFeng Zeng}}
\newcommand{\N}{\mathbb N}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\F}{F_{C,\lambda}}
\newcommand{\FF}{F_{k,\lambda}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Stable prime ideals in free commutative\\[4pt]Rota--Baxter algebras\par}
\medskip{\large PeiFeng Zeng\par}
\smallskip{\small Hunan University of Technology, Zhuzhou, Hunan, China\\
\href{https://orcid.org/0009-0005-4672-9619}{ORCID: 0009-0005-4672-9619}\quad
30 December 2026\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\end{center}
\begin{abstract}
Over any field and at any nonzero weight, the stable prime ideals of the free commutative Rota--Baxter algebra on one generator contain an order copy of the power set of the natural numbers. We prove this by extracting individual coefficients from Laurent polynomials. A series construction embeds the entire ideal poset of a polynomial ring in countably many variables, preserving and reflecting primality and radicality. In characteristic zero a formal integration operator gives the same ideal embedding at weight zero. For a finite nonempty set of generators over a field, the stable prime ideals satisfy the ascending chain condition exactly in positive characteristic at weight zero. The same criterion holds for stable radical ideals. We also give the corresponding criteria over commutative base rings. The one-generator power-set embedding at nonzero weight and a power identity at weight zero are formalized in Lean.
\end{abstract}

\section{Which ideals satisfy the ascending chain condition?}
If a commutative algebra carries a linear operator $P$, an ideal $I$ is
\emph{stable} if $P(I)\subseteq I$. An increasing chain of ordinary ideals need
not consist of stable ideals. Even a strictly increasing chain of stable ideals
can lose all its strict inclusions on taking radicals. We ask whether requiring
both stability and primality prevents such chains in a free Rota--Baxter algebra.

All algebras are commutative and unital, and algebra maps preserve the unit.
For a nonzero commutative ring $C$ with identity and $\lambda\in C$, the
operator $P$ is $C$-linear and satisfies
\begin{equation}\label{rb}
 P(a)P(b)=P\big(aP(b)+P(a)b+\lambda ab\big).
\end{equation}
Write $\F(X)$ for the free such algebra on a set $X$. Every map from $X$
to an algebra of the same weight extends uniquely to an algebra map commuting
with the operators. For existence see Guo~\cite[Theorem~2.1]{guo}.
A stable prime (respectively radical) ideal is a stable ideal that is prime
(respectively radical) in the ordinary ring sense.

Guo asked which classes of ideals satisfy the ascending chain condition
(ACC)~\cite[p.~492, question~(2)]{question}. For a Noetherian base,
the empty generating set gives ACC on stable ideals
\cite[Theorem~4.2]{guo}. For nonempty $X$ at weight zero, or infinite $X$
at any weight, ACC on stable ideals fails \cite[Corollary~4.5]{guo}.
Yu and Guo~\cite{yu} study ideals of the initial algebra, where $X$ is empty.
The finite nonempty case at nonzero weight already exhibits the following
phenomenon with just one generator: every subset of $\N$ can be encoded by
membership of a fixed sequence of elements in a stable prime ideal.

The construction in Section~2 uses only Laurent polynomials. Section~3
allows arbitrary polynomial relations among the encoded elements. For a
finite nonempty generating set over a field, the only case in which stable
primes or stable radical ideals satisfy ACC is zero weight in positive
characteristic (Section~4). Section~5 treats the base ring separately from
the weight and the characteristic.

\newpage
\section{One generator and finite Laurent polynomials}
Let $k$ be a field, $\lambda\in k^\times$, and $F=\FF(\{x\})$. Put
$\N=\{0,1,\ldots\}$. No assumption on the cardinality of $k$ is needed.

\begin{theorem}\label{main}
There are stable prime ideals $I_S$ of $F$, for $S\subseteq\N$, such that
\[
 I_S\subseteq I_U\quad\Longleftrightarrow\quad S\subseteq U.
\]
In particular, $F$ has an infinite strictly increasing chain of stable prime ideals.
\end{theorem}
\begin{proof}
Set $D=k[z_0,z_1,\ldots]$ and $L=D[t,t^{-1}]$. Let $E$ project onto the
terms of nonnegative degree in $t$. Both the image and the kernel are closed
under multiplication. Writing $f=E(f)+f_-$ and $g=E(g)+g_-$ gives
\[
 fE(g)+E(f)g-fg=E(f)E(g)-f_-g_-.
\]
Applying $E$ proves the identity of weight $-1$, so $-\lambda E$ has
weight $\lambda$. For each finite $s\subseteq\N$ let
\[
 e_s:F\longrightarrow (L,-\lambda E),\qquad
 x\longmapsto t+\sum_{j\in s}z_jt^{-j-1}
\]
be the homomorphism given by freeness. If $s\subseteq r$, setting all
$z_j$ with $j\notin s$ equal to zero commutes with $E$ and takes $e_r(x)$
to $e_s(x)$. By uniqueness the specialization takes $e_r(a)$ to $e_s(a)$
for every $a\in F$.

Define
\[
 I_S=\bigcap_{s\subseteq\N\setminus S,\;s\ \mathrm{finite}}\ker e_s.
\]
Each kernel is stable and proper, and the empty test is allowed. To prove
primality, suppose $a,b\notin I_S$. Choose admissible $s,r$ with
$e_s(a)\ne0$ and $e_r(b)\ne0$. By specialization both factors survive the
single test $s\cup r$. Since $L$ is a domain, $e_{s\cup r}(ab)\ne0$.

Increasing $S$ removes tests and enlarges $I_S$. To see the converse, put
$Q=(-\lambda)^{-1}P$, $u=Q(x)$ and $v=x-u$. For each $i\in\N$ set
\begin{equation}\label{witness}
 b_i=Q(vu^{i+1})-uQ(vu^i).
\end{equation}
Since $e_s(u)=t$, the two terms in \eqref{witness} give the sums of
$z_jt^{i-j}$ over $j\in s$ with $j\le i$ and $j<i$, respectively. Hence
\[
 e_s(b_i)=\begin{cases}z_i&i\in s,\\0&i\notin s.\end{cases}
 \qquad\text{Thus}\qquad b_i\in I_S\iff i\in S.
\]
Indeed, if $i\notin S$ the singleton $\{i\}$ is admissible. This proves the
order equivalence. For $S_n=\{i:i<n\}$ the element $b_n$ belongs to
$I_{S_{n+1}}\setminus I_{S_n}$.
\end{proof}

\noindent\textit{Example.} Over $\mathbb F_2$ at weight $1$, the test with
$s=\{0,2\}$ sends $v$ to $z_0t^{-1}+z_2t^{-3}$. At $i=2$ the two terms
of \eqref{witness} map to $z_0t^2+z_2$ and $z_0t^2$. Their difference is
$z_2$, whereas $b_1$ maps to zero. Using indeterminates rather than values
in the ground field makes the same test work over a finite field.

\newpage
\section{Embedding all polynomial ideals}
The finite tests suffice for coordinate ideals. To impose arbitrary relations
among the coefficients, it is convenient to retain all coefficients at once.

\begin{theorem}\label{embed}
Let $k$ be a field, $D=k[z_0,z_1,\ldots]$, and $X$ nonempty. If
$\lambda\ne0$ or $\operatorname{char}k=0$, there is an order embedding
from the ideals of $D$ into the stable ideals of $\FF(X)$ which preserves and
reflects both primality and radicality.
\end{theorem}
\begin{proof}
It suffices to treat one generator $x$: fix one element of $X$ and send it
to $x$ and all others to zero. The resulting homomorphism onto the free
algebra on $x$ has a section by freeness. Inverse image under a surjection
preserves and reflects the indicated properties.

\smallskip\noindent\emph{Nonzero weight.}
Replace $L$ by $D((t^{-1}))$, the series whose exponents in $t$ are bounded
above. Each product coefficient is a finite sum. The same projection $E$
works, since its kernel $t^{-1}D[[t^{-1}]]$ is closed under multiplication.
Use the map
\[
 \phi:F\longrightarrow (D((t^{-1})),-\lambda E),\qquad
 x\longmapsto t+\sum_{j\ge0}z_jt^{-j-1}.
\]
Formula~\eqref{witness} now gives $\phi(b_i)=z_i$ for every $i$.
For $J\lhd D$ let $K(J)$ be the kernel of $\phi$ followed by coefficient
reduction modulo $J$. This reduction commutes with the projection, so $K(J)$
is stable. The assignment is monotone and
\[
 f(b_0,b_1,\ldots)\in K(J)\quad\Longleftrightarrow\quad f\in J
 \qquad(f\in D).
\]
This reflects inclusion. Products and powers of these lifts also reflect
primality and radicality; properness is detected by $1$. Conversely, a domain
or a reduced coefficient ring gives a domain or a reduced series ring,
respectively, by considering the highest term of a product or a power.
The quotient by $K(J)$ embeds in this ring.

\smallskip\noindent\emph{Weight zero and characteristic zero.}
On $B=D[y,t]$ let $M:B\to D[t]$ be $D[t]$-linear with $M(1)=1$ and
$M(y^{i+1})=z_i$. Define $R(f)=\int_0^t M(f)(s)\,ds$ by formal integration.
Since $R(f),R(g)\in D[t]$, both $R(f)R(g)$ and $R(fR(g)+R(f)g)$ have
derivative $M(f)R(g)+R(f)M(g)$ and zero constant term. This proves
\eqref{rb} at weight zero. Send $x$ to $y$ and reduce coefficients modulo
$J$. Both operations defining $R$ descend to the quotient. The resulting
kernel $K(J)$ is stable and monotone in $J$.

Here $P(1)$ maps to $t$ and $P(x^{i+1})$ to $tz_i$. For $f\in D$ of degree
at most $d$, homogenize to degree $d$ with a new variable, then substitute
$P(1)$ for that variable and $P(x^{i+1})$ for $z_i$. This lift maps to
$t^df$ before reduction. It belongs to $K(J)$ exactly when $f\in J$.
Products and powers of lifts have the same test, with degrees added.
This proves reflection as above. Preservation follows from the corresponding
properties of $(D/J)[y,t]$.
\end{proof}

\newpage
\section{The exceptional case over a field}
At zero weight in prime characteristic $p$, the vanishing $P(a)^p=0$ also
follows from Guo's congruence $P(a)^p\equiv\lambda^{p-1}P(a^p)\pmod p$
\cite[Proposition~3.3(4)]{stirling}. We use the elementary identity below
because it applies directly when a composite integer kills the base ring.

\begin{lemma}\label{power}
For a Rota--Baxter algebra of weight zero over any commutative base and
any integer $m\ge1$,
\begin{equation}\label{poweridentity}
 P(a)^m=mP\big(aP(a)^{m-1}\big).
\end{equation}
If a positive integer $N$ vanishes in the base, then $P(a)^N=0$ for every
$a$, and every radical ideal contains the image of $P$.
\end{lemma}
\begin{proof}
The case $m=1$ is immediate. Write $q=P(a)$. Multiplying the induction
hypothesis by $q$ and applying \eqref{rb} at zero weight gives
\begin{align*}
 q^{m+1}&=mP\big(aP(aq^{m-1})+q(aq^{m-1})\big)\\
 &=P\big(a\,mP(aq^{m-1})\big)+mP(aq^m)=(m+1)P(aq^m).
\end{align*}
Take $m=N$ and use the definition of a radical ideal.
\end{proof}

For any base $C$ and any weight, let $H$ be the ordinary ideal generated
by $P(\F(X))$. It is stable since it contains the entire image. The quotient
has zero operator and is canonically $C[X]$: its maps to any algebra with
zero operator are specified freely by the images of $X$. In particular, every
ideal containing $H$ is stable, and the ordinary ideal correspondence applies.

\begin{theorem}\label{field}
Over a field $k$, for $X$ finite and nonempty, ACC holds on the stable prime
ideals of $\FF(X)$ if and only if $\lambda=0$ and $\operatorname{char}k>0$.
The same equivalence holds for stable radical ideals. The class of all stable
ideals never satisfies ACC in this range of $X$.
\end{theorem}
\begin{proof}
Outside the stated exceptional case, apply Theorem~\ref{embed} to the prime
ideals $(z_i:i<n)$, $n\in\N$. In the exceptional case, Lemma~\ref{power}
puts $H$ in every radical ideal. The prime and radical ideal posets therefore
identify with those of $k[X]$, and the Hilbert basis theorem applies.

For all stable ideals the remaining zero-weight assertion is already in
\cite[Corollary~4.5]{guo}. Here is a direct example. Give $V=\bigoplus_{i\ge0}ke_i$
the $k[y]$-module structure $fv=f(0)v$, and form the square-zero extension
$k[y]\oplus V$. Set $R(f+v)=\sum_i [y^i]f\,e_i$. Both sides of \eqref{rb}
vanish since $V^2=0$ and $R(V)=0$. Sending one generator to $y$ and the
rest to zero gives a surjection, as $R(y^i)=e_i$. Pull back the stable ideals
$\operatorname{span}_k\{e_i:i<n\}$.
\end{proof}
For infinite $X$, distinct variables already give a strict prime chain in
the zero-operator quotient. The empty case over a field is covered by
\cite[Theorem~4.2]{guo}.

\newpage
\section{General base rings}
\begin{theorem}\label{base}
Let $C$ be a nonzero commutative ring with identity, $X$ finite and nonempty,
and $\lambda\in C$. For either class, prime ideals or radical ideals, the
stable members of that class in $\F(X)$ satisfy ACC if and only if all three
conditions hold:
\begin{enumerate}\setlength{\itemsep}{0pt}
\item the corresponding class of ideals of $C$ satisfies ACC;
\item $N\cdot1_C=0$ for some positive integer $N$;
\item $\lambda$ is nilpotent.
\end{enumerate}
The full class of stable ideals of $\F(X)$ does not satisfy ACC.
\end{theorem}
\begin{proof}
The zero-operator quotient followed by evaluation at zero maps onto $C$,
so the first condition is necessary. To prove the last assertion, map to the
free algebra on $X$ over any residue field at a maximal ideal, with the induced
weight. This map is onto: its image contains the field and the generators and
is stable. Apply Theorem~\ref{field} and pull back the chain of stable ideals.

If $\lambda$ is not nilpotent, take a prime $\mathfrak p$ avoiding it.
If no positive integer vanishes, localize at the positive integers and contract
a prime of the resulting nonzero ring. In this second case $\mathfrak p$ avoids
all positive integers. In either case $k=\operatorname{Frac}(C/\mathfrak p)$
has nonzero induced weight or characteristic zero. Theorem~\ref{field} gives
a strictly increasing chain of stable primes over $k$. The natural map
\[
 \F(X)\longrightarrow F_{k,\bar\lambda}(X)
\]
need not be surjective. Its image spans the target over $k$, since the span is
a stable $k$-subalgebra containing the generators. Thus each witness to a
strict inclusion can be multiplied by a common nonzero denominator from
$C/\mathfrak p$ to put it in the image. This scalar is a unit over $k$, so the
witness still separates the two ideals. Contraction gives a strict chain.

Conversely, in the quotient by any stable radical ideal the image of $\lambda$
is nilpotent and hence zero. The induced operator has weight zero, and
Lemma~\ref{power} makes it zero because the quotient is reduced. Thus all
stable radical ideals contain $H$ from Section~4. The stable prime and stable
radical ideals correspond exactly to the respective classes in $C[X]$.

For primes, an ascending chain contracts to a chain in $C$, eventually
constant at some $\mathfrak p$. Modulo $\mathfrak p$ and after localization,
its tail corresponds to a chain in $\operatorname{Frac}(C/\mathfrak p)[X]$.
No strict inclusion is lost, by the prime correspondence for localization.
The Hilbert basis theorem finishes the prime case. The next lemma, applied
one variable at a time, finishes the radical case.
\end{proof}

\newpage
\noindent The following polynomial extension result is the Noetherian
spectrum theorem of Ohm and Pendleton~\cite{op}. We include a proof to
make clear that the base need not be a Noetherian ring.
\begin{lemma}\label{polynomial}
If the radical ideals of a commutative ring $C$ satisfy ACC, so do those of
$C[y]$.
\end{lemma}
\begin{proof}
The condition is equivalent to every ideal $J$ containing a finite subset
$T$ with $\sqrt{(T)}=\sqrt J$. Indeed, otherwise one can keep adjoining
members of $J$ outside the radical of the ideal already generated. Conversely,
apply the finite-subset condition to the union of a chain of radical ideals.

If the conclusion fails, choose a radical ideal $H$ of $C$ maximal such
that $(C/H)[y]$ fails the condition. Such an ideal exists: the nilradical
is a candidate since adjoining a polynomial variable to a nil ideal gives
a nil ideal. Put $B=C/H$. If $B$ is not a domain, take $a,b\ne0$ with
$ab=0$. For any $J\subseteq B[y]$ an ideal, its images modulo $\sqrt{(a)}$
and $\sqrt{(b)}$ have finite witnesses by maximality. Lift the two lists
inside $J$ and take their union. Every prime containing this list contains
$a$ or $b$, hence contains $J$. This gives the required radical equality,
a contradiction.

Thus $B$ is a domain. For nonzero $J\subseteq B[y]$ choose $0\ne f\in J$
of least degree, with leading coefficient $c$. In $B_c[y]$ division by $f$
gives $J_c=(f)$: any nonzero remainder of smaller degree in $J_c$ could
be cleared of denominators to contradict minimality. Lift a finite witness for
the image of $J$ modulo $\sqrt{(c)}$ inside $J$ and add $f$. Every prime
containing the resulting list contains $J$, by reduction if it contains $c$
and localization otherwise. The zero ideal needs no generators. This is again
a contradiction.
\end{proof}

\section*{Verification and provenance}
The \href{https://github.com/AmiyaRabbit123/baxter-prime-lean/tree/a1a5b3b2a354933238539c15a7b2c3e55ba6b22f}{Lean 4.36.0 project (commit \code{a1a5b3b})} uses Mathlib v4.36.0.
Theorem~\ref{main} is formalized as \code{powerset_embedding} and
\code{infinite_prime_chain} under the one-generator universal property.
The field case of Lemma~\ref{power} is formalized as \code{zero_power},
\code{killed_power} and \code{radical_contains_image}. The
\href{https://github.com/AmiyaRabbit123/baxter-prime-lean/actions/runs/52716629038}{mechanical comparison}
checks the proofs in \code{Solution.lean} against the five statements in
\code{Challenge.lean}. Free-object existence, the stronger embedding in
Section~3, the quotient arguments and the ACC classifications are not
formalized here.

PeiFeng Zeng supplied the problem collection and requested a solution.
OpenAI GPT-6.3 Astra in Codex selected the question, developed the arguments,
searched the literature, wrote the Lean proofs and drafted the manuscript.
The text is primarily AI-generated. No part has been checked and understood
by a human. Mechanical checking is not peer review and does not establish
priority.


\begingroup\small
\begin{thebibliography}{9}\setlength{\itemsep}{1pt}
\bibitem{question} L. Guo. Problems in Rota-Baxter algebras. In \emph{10000 Selected Problems in Sciences: Mathematics}, Science Press, Beijing, 2009, pp.~492--493 (in Chinese). ISBN 978-7-03-024267-9.
\bibitem{guo} L. Guo. \href{https://doi.org/10.1142/S0218196702001152}{Ascending chain conditions in free Baxter algebras}. \emph{Int. J. Algebra Comput.} \textbf{12} (2002), 601--622. \href{https://arxiv.org/abs/math/0404441}{arXiv:math/0404441}.
\bibitem{yu} H. Yu and L. Guo. \href{https://doi.org/10.1080/00927872.2018.1530248}{Characteristics of Rota--Baxter algebras}. \emph{Comm. Algebra} \textbf{47} (2019), 2157--2171. \href{https://arxiv.org/abs/1511.00936}{arXiv:1511.00936}.
\bibitem{stirling} L. Guo. \href{https://arxiv.org/abs/math/0402348}{Baxter algebras, Stirling numbers and partitions}. arXiv:math/0402348v1, 2004.
\bibitem{op} J. Ohm and R. L. Pendleton. \href{https://doi.org/10.1215/S0012-7094-68-03565-5}{Rings with Noetherian spectrum}. \emph{Duke Math. J.} \textbf{35} (1968), 631--639.
\end{thebibliography}\endgroup
\end{document}